\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Extending the cyclic construction in Turán's tetrahedron problem},
 pdfauthor={Mack Grenfell (contributor)},
 pdfsubject={Finite extensions of a balanced 3-graph. AI-assisted research and writing. Partial Lean arithmetic checks.},
 linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-15pt plus -3pt minus -2pt}{6pt}{\large\bfseries\color{charcoal}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-11pt plus -2pt minus -1pt}{4pt}{\normalsize\bfseries\color{charcoal}}}
\makeatother
\newtheoremstyle{paper}{7pt}{7pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\head}[1]{\par\smallskip\noindent{\bfseries\color{charcoal}#1}\enspace}
\newcommand{\K}{K^{(3)}_4}
\newcommand{\bin}[1]{\binom{#1}{2}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\defi}{\Delta}
\newcommand{\zz}{\mathbb Z}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23.5}{27}\selectfont\bfseries Extending the cyclic construction\\in Turán's tetrahedron problem\par}
\vspace{8pt}
{\large Mack Grenfell\enspace{\small\itshape (contributor)}\hfill{\normalsize 22 December 2026}\par}
\vspace{12pt}
{\small\textbf{Abstract.}
Fix the balanced cyclic triple system on $3m$ vertices inside a tetrahedron-free
$3$-graph. We determine the maximum number of edges after adding one, two
or three vertices, for every $m\ge1$. It equals the count obtained by enlarging
distinct parts. We classify all maximum one-vertex links. For two vertices,
raising their codegree from $2m$ to $2m+k$ costs exactly $\bin{k+1}$ edges
in their links to the original vertices. This quadratic cost gives the
three-vertex bound by integer rounding. We describe all maximisers containing
the triple of new vertices and give a recursive criterion for the other case.
On the original vertex set we also bound the possible gain after deleting
$b$ cyclic edges by $800b^{4/3}/m$.\par}
\endgroup

\section{The extension problem}\label{sec:main}
A tetrahedron is the $3$-graph $\K$ of all four triples on four vertices.
Let $V=V_0\sqcup V_1\sqcup V_2$, with $|V_i|=m\ge1$ and indices modulo
three. Write $T=T_m$ for Turán's cyclic construction~\cite{Turan}.
Its edges are the transversals and the triples with two vertices in $V_i$
and one in $V_{i+1}$. The two counts we need are
\[
 e(T)=m^3+3m\bin m=\frac{5m^3-3m^2}{2},
 \qquad M=M_m=\frac{5m^2-m}{2}.
\]
An extension is a tetrahedron-free $3$-graph $H$ on $V$ and $r$ further
vertices with $T\subseteq H[V]$. We keep the old vertices and their
cyclic classes fixed throughout.

\begin{theorem}\label{main}
For $1\le r\le3$ the largest possible value of $e(H)-e(T)$ is
\[
 \begin{array}{@{}l@{\qquad}c@{\qquad}c@{\qquad}c@{}}
 r&1&2&3\\ \hline
 \text{increment}&M&2M+2m&3M+6m+1
 \end{array}
\]
All three values are attained by putting one new vertex in each of $r$
distinct classes and applying the same cyclic rule.
\end{theorem}

The hypothesis fixes every old triple. Indeed, a four-set with three
vertices in one class misses their triple. In types $2+2$ and $2+1+1$ one
can take a repeated class together with a vertex in its preceding class
to find a nonedge. Thus the cyclic rule works for arbitrary part sizes.
Conversely, adding an old triple inside one class completes a tetrahedron
with any vertex in the next class. Adding a missing two-class triple does
the same with any vertex in the third class. Hence $H[V]=T$.

For example, $T_2$ has 14 edges. The three maxima above give totals
of 23, 36 and 54. At the middle order the pair of new vertices can have
codegree four or five at equality. In the second case exactly one of the
two links on the old vertices falls short of its individual maximum,
by one edge. The proof quantifies this tradeoff for every codegree.

\vfill
\noindent\begin{minipage}{\linewidth}\footnotesize
\rule{32mm}{.4pt}\par\smallskip
\textbf{AI disclosure.}
Claude Opus 5.6 contributed mathematical arguments. OpenAI Codex developed,
checked and wrote this manuscript. Lean checks selected arithmetic only.
No human verification, peer review or priority is claimed. See Section~\ref{record}.
\end{minipage}
\newpage

\section{Links and the scope of the results}\label{setup}
For a new vertex $x$ let $L_x$ be the ordinary graph on $V$ whose edges
are the pairs $uv$ with $xuv\in H$. For two new vertices put
$S_{xy}=\{u\in V:xyu\in H\}$. We call a graph on $V$ \emph{admissible}
if no edge of $T$ spans a triangle in it. With at most three new vertices,
the extension conditions are precisely
\begin{align}
 &L_x\ \text{is admissible for each }x,\label{adm}\\
 &S_{xy}\ \text{is independent in }L_x\cap L_y\ \text{for each }xy,\label{ind}\\
 &S_{xy}\cap S_{xz}\cap S_{yz}=\varnothing\quad\text{if }xyz\in H.\label{common}
\end{align}
These correspond to tetrahedra with one, two and three new vertices.
In particular the pair constraint is a vertex cover condition on the
complement $V\setminus S_{xy}$.

Put $d_x=M-e(L_x)$ and $s_{xy}=|S_{xy}|-2m$. Sections~\ref{links}
and~\ref{pair} prove the sharp inequalities
\begin{equation}\label{cost}
 d_x\ge0,\qquad
 d_x+d_y\ge\bin{k+1},\qquad k=\max(0,s_{xy}).
\end{equation}
One missing link edge can pay for two increases in codegree.
Section~\ref{three} explains the role of the triple $xyz$ in this accounting.

\head{Comparison with other formulations.}
Taking complements turns the problem into covering each four-set by
a triple. In that convention $T$ becomes a cover of limiting density
$4/9$. The constructions of Brown and Kostochka~\cite{Brown,Kostochka}
illustrate nonuniqueness at the cyclic count. Our counts of equality links distinguish labelled choices over
a specified copy of $T$. They do not count isomorphism classes of covers.

There is a concrete overlap with the orientation method of
Fon-der-Flaass~\cite{FDF,RazF}. In the tetrahedron-free convention one
retains triples with no isolated vertex and no vertex sending two arcs
within the triple. Orient the old pairs from $V_i$ to $V_{i+1}$, leaving
pairs within a part unoriented. Section~\ref{links} identifies the links
obtained by placing one vertex in a part and varying the incident arcs.
The upper bound allows \emph{every} admissible graph as a link, including
one exceptional type outside that representation. Appendix~\ref{orient}
treats the orientation family separately.

A different restriction, studied by Razborov and Pikhurko~\cite{Raz,Pik},
also excludes four-sets spanning exactly one edge in the tetrahedron-free
convention. We impose no such induced condition. For example, a new isolated
vertex together with any old edge spans just one edge. The finite identity
in Appendix~\ref{variance} records where this statistic enters.
No general density bound follows from Theorem~\ref{main}. Neither the
existence of a large cyclic core in an arbitrary extremal graph nor
the conjectured density $5/9$ is established here.

\section{One vertex and all maximum links}\label{links}
For disjoint sets $A,B$, write $AB$ for the set of all pairs between
them and $[A]$ for the pairs inside $A$. Use $A,B,C$ in cyclic order
starting at $V_i$. Given $Y\subseteq B$, $Z\subseteq C$, put $W=C\setminus Z$
and define
\begin{equation}\label{family}
 F_i(Y,Z)=AB\ \cup\ AW\ \cup\ YZ\ \cup\
 ([B]\setminus[Y])\ \cup\ ([C]\setminus[W]).
\end{equation}
In the orientation description above, place $x$ in $A$ and direct its
outgoing arcs to $Y\cup W$, with the other cross arcs directed towards
$x$. Reading the triples through $x$ gives exactly~\eqref{family}.

\begin{theorem}\label{link}
Every admissible graph $L$ has at most $M$ edges. Equality holds precisely
for the graphs $F_i(Y,Z)$ with $|Y|-|Z|\in\{0,1\}$, together, when $m=2$,
with the copies of $K_{3,3}$ splitting each old class between the two sides.
\end{theorem}

Indeed $A,Y,W$ are independent, and no vertex in $C$ sees both $A$ and $B$.
This checks admissibility in~\eqref{family}. With $p=|Y|$, $q=|Z|$ the count is
\begin{equation}\label{fcount}
 m^2+m(m-q)+pq+2\bin m-\bin p-\bin{m-q}
 = M-\frac{(p-q)(p-q-1)}2 .
\end{equation}
Both consecutive integers at the minimum matter, even for large $m$.
The split graph has nine edges and no triangle. Since no old class
is independent in it, it cannot be represented by~\eqref{family}.

\subsection{Reduction to weighted groups}
Choose a maximum admissible $L$. Nonadjacent vertices of the same class
have equal degree. Otherwise, replacing the lower-degree vertex by a
nonadjacent copy of the other gains edges, and every new forbidden
triangle would give an old one. If $ab,bc$ are nonedges within a class
and $ac$ is an edge, replacing $a,c$ together by two copies of $b$ gains
one edge, since the degree sum counted $ac$ twice. Thus nonadjacency,
including equality, partitions each class into independent \emph{groups}.
Distinct groups within a class are completely joined.

Choose a representative of each group. Replace the other vertices of
each group by copies of its representative, one group at a time.
The count is preserved, as are the groups and any earlier twin relations.
The adjacency of two groups is now that of their representatives.
We first analyse this graph, postponing the removal of the copying step.

A group $K$ can be joined to at most one group in the preceding class,
since two vertices in distinct such groups are adjacent. Write $K\to f(K)$
for that neighbour, using a null symbol of weight zero if absent.
The arrows have no directed triangle. Put $P=\sum_K |K||f(K)|$.
Counting the pairs within classes gives
\begin{equation}\label{delta}
 \defi=2(M-e(L))=2m^2-m-2P+\sum_K |K|^2 .
\end{equation}
Whenever we retain squares of only some named groups, we use the total
weight of the remaining groups as a lower bound for their squares.
Equality then requires every remaining group to be a singleton.

\subsection{Three ways a largest group can miss its target}
Choose largest groups $A,B,C$ in cyclic order, now using these letters
for groups, with weights $a,b,c$. At least one of the three arrows to
the preceding chosen group fails. We may rotate to any failure, written
$A\not\to C$. Put $t=m-a$ and $J(h)=h(h-1)$, nonnegative on the integers.

\head{Case 1. The arrow from $A$ is absent.}
Here $P\le tc+ma+mb$. Keeping the three squares in~\eqref{delta} gives
\[
 \defi\ge J(b-m)+J(a+c-m)\ge0 .
\]
Equality requires $b=m$ and $a+c\in\{m,m+1\}$. All groups in the third
class point to $B$, which points to a group $A^*$ of weight $a$.
Every group in the first class other than $A$ points to a group of weight
$c$. If $A^*$ pointed anywhere, there would be a directed triangle, so
$A^*=A$. The target of the remaining first-class vertices is a common
group $Y$ of weight $c$. It is unique if $c>1$, and otherwise $t\le1$.
If $t=0$ choose any such $Y$. This is~\eqref{family} centred on the
second class, with $Z$ the first class minus $A$.

\head{Case 2. We have $A\to C'\ne C$ and $C'\not\to B$.}
Set $z=|C'|$, $w=|f(C')|$, $r=\max(0,a-t)$. Thus
$1\le z\le c$, $z+c\le m$ and $b+w\le m$. If $w>0$, the target of
$C'$ cannot point to $A$. Its own target has weight at most $\min(a,t)$.
Consequently
\[
 P\le az+tc+ma-wr+(m-z)b+zw.
\]
Keeping the squares for $a,b,c,z,w$ yields
\begin{align}
 \defi\ge{}&(b-m+z)^2+(w-z)^2+2wr \notag\\
            &+J(c-t)+z(2t-z-1)+(m-b-w).\label{second}
\end{align}
If $z\le t$, each term is nonnegative. Equality forces $z=2t-1\le t$,
so $t=z=w=1$. Then $r=0$ and $m\ge2z$ force $m=2$, $a=b=c=1$.

For $z>t$ use the identity
\[
 J(c-t)+z(2t-z-1)=t(t+1)-2z+(c-z)(c+z-2t-1).
\]
The last product is at least $c-z$. If $w\ge1$, then $2wr\ge4(z-t)$,
giving $\defi\ge t(t-1)+2(z-t)>0$. If $w=0$, write $s=m-b$.
Now
\[
 \defi\ge t(t+1)+(z-1)^2+(c-z)+\big((s-z)^2+s-1\big).
\]
The bracket is nonnegative since $s\ge0$, $z\ge1$. Equality requires
$t=0$, $c=z=1$ and $s\in\{0,1\}$. All second-class groups point to $A$,
which points to $C'$. The latter has no target. The other third-class
vertices are singletons pointing to a common group $Y$ of weight $b$.
Indeed if $b=1$ then $m=2$ and only one vertex needs a target.
This is~\eqref{family} centred on the first class, with $Z$ the third
class minus $C'$.

\head{Case 3. No failure admits either preceding case.}
Then $A\to C'\to B$ forces $B\not\to A$. Applying the case hypothesis
at $B$ and then at $C$ gives
\[
 A\to C'\to B\to A'\to C\to B'\to A,
 \qquad A'\ne A,\quad B'\ne B,\quad C'\ne C.
\]
Put $u=|A'|$, $v=|B'|$, $z=|C'|$. Thus $1\le u\le\min(a,t)$,
$1\le v\le\min(b,m-b)$, $1\le z\le\min(c,m-c)$. We have
\[
 P\le az+tc+bu+(m-b)a+mb-c(b-v).
\]
Keeping the squares for $a,u,b,c,z$ (so $v$ is in the remaining mass) gives
\begin{align}
 \defi\ge{}&2t(a-u)+(a-z)^2+(t-c)^2+(b-t-u)^2\notag\\
 &+2c(b-v)+(m-b)+(m-c-z)-(a+u).\label{third}
\end{align}
If $d=a-u\ge1$, then
\[
 2td-(a+u)=2(t-u)d+(2u-1)(d-1)-1.
\]
Since $v\ge1$, the term $m-b$ covers the unit. For equality we would need $t=u$ and
$a=z$, impossible since then $a>m/2\ge z$.
If $a=u$, then $2a\le m$ and the last square is $(m-b)^2$.
For $2b\le m$, the bound is at least $(m-b)^2-b$, zero only if $b=1$,
$m=2$. For $2b>m$ we have $v<b$, so $2c(b-v)\ge c+z$ and the bound
is at least $(m-b)+(m-2a)>0$.

The outstanding possibility in Cases 2 and 3 has $m=2$ and six singleton
groups. Equation~\eqref{delta} forces all six arrows to exist.
On each class $f^3$ has no fixed point and hence swaps its two vertices.
The arrows form a six-cycle. The three within-class edges join opposite
vertices of that cycle, giving precisely the split $K_{3,3}$.

\subsection{Recovering the original graph}
It remains to show that copying did not conceal other maxima.
All choices of representatives give graphs on the list with the same
groups. We show that two such graphs agreeing away from a group $K$
of size at least two agree everywhere. Then changing one representative
at a time has no effect. Since any two vertices in different groups can
be chosen simultaneously, this recovers the original graph.

Here $m\ge2$ and the split exception is impossible. Call an old class
\emph{full} if it is a single group. In the notation of~\eqref{family},
$A$ is full, $B$ is full exactly if $p=m$, and $C$ exactly if $q=0$.
There are at most two full classes. With just one, the centre $A$ is
fixed, and $1\le q\le p\le m-1$. If $K=A$, the nonempty rectangle $YZ$
determines $Y,Z$. If $K=Y$, the groups determine $Y$ and the edges
$AW$ determine $W$. If $K=W$, the groups determine $W$ and the edges
from $Z$ to $B$ determine $Y$. There are no other possibilities.

With two full classes, label them $A,B$ in cyclic order.
Inspection of~\eqref{family} gives a complete $AB$, a clique on $C$,
and complementary neighbourhoods in $C$ for $A$ and $B$, the former of
size at most one. The full class other than $K$ determines both.
This proves Theorem~\ref{link}.\hfill$\square$

\head{Counting with labels.}
We can require $q\ge1$, since $q=0$ merely duplicates the link obtained
by enlarging the preceding part. The resulting representations are unique.
For $m\ge2$ this follows from the preceding description (with two full
classes the normalised centre is the earlier one), and for $m=1$ they are
the three paths on three vertices. Vandermonde's identity now gives
\begin{equation}\label{number}
 3\left[\binom{2m+1}{m}-m-1\right]+4\cdot\ind_{\{m=2\}} .
\end{equation}
Indeed summing $\binom mp\binom mq$ over $p=q,q+1$ gives
$\binom{2m+1}m$ before dropping the $m+1$ choices with $q=0$.
The split bipartitions contribute $2^3/2=4$.

\section{Two vertices at prescribed codegree}\label{pair}
Fix $x,y$ and abbreviate $S=S_{xy}$, $R=V\setminus S$.
We use the multiplicity $\mu(uv)$ of a pair in $L_x,L_y$, calling it
\emph{null}, \emph{single} or \emph{double} according as this is $0,1$ or $2$.
Inside $S$ no pair is double. In a triple of $T$ two double pairs force
the third to be null, by~\eqref{adm}.

\begin{theorem}\label{two}
For $0\le j\le3m$, the maximum increment with $|S|=j$ is
\[
 2M+j-\bin{k+1},\qquad k=\max(0,j-2m).
\]
In particular the unrestricted maximum occurs just at $j=2m,2m+1$.
\end{theorem}

\begin{lemma}\label{delete}
If $|S|=2m+k$ with $k\ge1$, some transversal in $S$ meets at most
$10m-k-6$ link edges counted with multiplicity.
\end{lemma}

\begin{proof}
Write $S_i=S\cap V_i$, $R_i=R\cap V_i$ and $\rho_i=|R_i|$. Thus
$\sum_i\rho_i=m-k$ and $|S_i|=k+\rho_{i-1}+\rho_{i+1}$.
For $u\in S_i$, let $p(u)$ count its double pairs to $R_{i+1}$,
and $z(u)$ its null pairs in $S_i$. For $r\in R_{i+1}$ the set
$D_r$ of its double neighbours in $S_i$ is pairwise null. Hence
\[
 \sum_{u\in S_i}\frac{p(u)}{1+z(u)}
 =\sum_{r\in R_{i+1}}\sum_{u\in D_r}\frac1{1+z(u)}
 \le\rho_{i+1}.
\]
Each vertex with $p(u)>z(u)$ contributes at least one. In particular
\[
 G_i=\{u\in S_i:p(u)\le z(u)\}
 \quad\text{satisfies}\quad |G_i|\ge k+\rho_{i-1}.
\]

Independently choose $a_i$ uniformly from $G_i$. Let $N_i$ count null
pairs from $a_i$ to $S_{i+1}$ and let $Q_i$ count $r\in R_i$ double
to both $a_i,a_{i+1}$. For $Q_i>0$ the pair $a_i a_{i+1}$ must be null,
by the triple $ra_i a_{i+1}$. Thus
\begin{equation}\label{mean}
 {\mathbb E}(Q_i\mid a_i)\le
 \frac{\rho_i N_i}{|G_{i+1}|}\le\frac{\rho_i N_i}{k+\rho_i}\le N_i .
\end{equation}

Let $\tau=\{a_0,a_1,a_2\}$. For each $r\in R_i$ the pair to $a_{i-1}$
costs at most one plus its double indicator. The two pairs to $a_i,a_{i+1}$
cost at most three plus the indicator that both are double.
Thus the multiplicity from $\tau$ to $R$ is at most
$4(m-k)+\sum_i(p(a_i)+Q_i)$. Inside $S$, precisely $3|S|-6$ pairs
meet $\tau$, each costing at most one. The null pairs counted by
$z(a_i)$ and $N_i$ are distinct, since they occupy six different
class types. Adding the two bounds gives at most
\[
 4(m-k)+3(2m+k)-6
 +\sum_i\big(p(a_i)-z(a_i)+Q_i-N_i\big).
\]
The sum has nonpositive expectation. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{two}]
Theorem~\ref{link} suffices up to $j=2m$. For $j=2m+k$ induct on $k$,
allowing the empty core as order zero. Deleting the transversal in
Lemma~\ref{delete} leaves order $m-1$ with $|S|-3=2(m-1)+(k-1)$.
The difference between successive proposed bounds for the \emph{link sum} is
\[
 \left(2M_m-\bin{k+1}\right)-
 \left(2M_{m-1}-\bin k\right)=10m-k-6.
\]
The lemma therefore proves~\eqref{cost}.

For sharpness take $A,B,C$ in cyclic order starting at $V_0$, and
$U\subseteq B$ of size $k$. Use
\[
 L_x=F_0(B\setminus U,C),\qquad L_y=F_1(C,A),\qquad S=A\cup C\cup U .
\]
Their intersection is $(B\setminus U)C$, so~\eqref{ind} holds.
By~\eqref{fcount} the deficits are $\bin{k+1}$ and zero.
For $j<2m$ shrink $S$ in the example with $k=0$.
Finally the increment at $2m+k$ equals $2M+2m-\bin k$.
\end{proof}

\subsection{An equality criterion by deletion}\label{recurse}
Call a pair \emph{tight} if equality holds in~\eqref{cost} for its link
sum. At $|S|=2m$ the starting configurations are two maximum links and
a cover $R$ of their intersection of size $m$. At order zero there is
just the empty configuration. The following rule generates all tight
pairs of positive excess by adding a transversal to a tight pair of excess
one less, keeping $R$ fixed. Throughout the rule require~\eqref{adm}
and~\eqref{ind}.

\begin{proposition}\label{rule}
For $k\ge1$, tightness is equivalent to the existence of a transversal
$\tau=\{a_0,a_1,a_2\}$, $a_i\in S_i$, whose deletion gives a tight pair and
which satisfies the following conditions.
\begin{enumerate}
\item For each $i$, $p(a_i)=z(a_i)$ and every pair from $a_i$ to
$S\setminus S_i$ is single.
\item For each $r\in R_i$ we have $\mu(ra_{i-1})\ge1$ and
$\mu(ra_i)+\mu(ra_{i+1})=3$.
\end{enumerate}
\end{proposition}
\begin{proof}
If the pair is tight, every choice from the product of the $G_i$
loses at least $10m-k-6$ by the bound on what remains. The expected
loss is at most this number, so every choice loses exactly this much
and leaves a tight pair. By~\eqref{mean} the expected loss is at most
\[
  10m-k-6-\sum_i\left(
  \mathbb E[z(a_i)-p(a_i)]+\frac{k}{k+\rho_i}\mathbb E[N_i]\right).
\]
Each subtracted term is nonnegative and $k>0$. Thus for every choice
$p(a_i)=z(a_i)$ and $N_i=Q_i=0$ for all $i$. Every null pair inside
$S$ meeting $\tau$ must be counted by some $z(a_i)$, and the bounds
at each $r\in R$ must be exact. This gives the two conditions. Conversely they give loss
exactly $10m-k-6$, so tightness of the remaining pair implies
tightness of the original pair.
\end{proof}

\head{The transversal matters.}
One cannot require every cross-class pair to occur in at least one link.
For $m=3$ take $A=\{0,1,2\}$, $B=\{3,4,5\}$, $C=\{6,7,8\}$
in cyclic order starting at $V_0$. With $R=\{0,3\}$ take
\[
 L_x=F_1(\{6\},\{0\}),\qquad
 L_y=[A]\cup[B]\cup AC\cup\{0\}\{4,5\}\cup\{3\}C.
\]
In $L_y$ the two ends of any $AB$ edge lack a common neighbour in $C$,
and the preceding-class neighbourhoods are independent. The links have $21$ and $20$ edges. All double pairs
meet $R$, yet $\{0,3\}$ is null.

\subsection{Covers of two maximum links}\label{covers}
The next description makes the starting step of Proposition~\ref{rule}
explicit. We use normalised representations ($q\ge1$).
For $m\ge2$ a cover of size $m$ requires distinct centres and excludes the split exception, as proved below. Rotate and exchange links to write
\[
 L_x=F_0(P,Q),\quad L_y=F_1(D,E),\qquad
 P\subseteq B,\quad Q,D\subseteq C,\quad E\subseteq A,
\]
where $A,B,C$ start at $V_0$ after rotation.
\begin{lemma}\label{cover}
For $m\ge2$, all covers $R$ of size $m$ are given by the following table.
Rows may overlap.
\[
\begin{array}{ll}
\toprule
 R & \text{Condition}\\
\midrule
 B & Q=D=C\\
 (A\setminus E)\cup D & Q\subseteq D,\quad |D|=|E|\\
 P\cup(C\setminus Q)&D=C,\quad E=A,\quad |P|=|Q|\\
\bottomrule
\end{array}
\]
For $m=1$ each maximum link is a path. Equal paths require the middle
vertex as a cover, and distinct paths allow either end of their common edge.
\end{lemma}

\begin{proof}
Two links with the same centre $A$ share $AB$ and some edge of $[C]$.
Indeed one can choose a pair meeting both nonempty $Z$-sets in~\eqref{family}.
Covering $AB$ alone uses all $m$ vertices in $A$ or all in $B$.
A split exception and a family link share a matching of size two in
$AB$ and the edge in $C$. Two distinct split exceptions intersect in
disjoint copies of $K_{2,2}$ and $K_{1,1}$ (compare their two cuts),
and equal ones require three vertices as well. This justifies the reduction.

For distinct centres the common pairs are
\[
 B(A\setminus E),\quad PQ,\quad (D\setminus Q)E,\quad
 [C]\setminus\big([C\setminus Q]\cup[D]\big).
\]
The cover $B$ works exactly when $D\subseteq Q$ and the last set is empty,
equivalently $Q=D=C$. In fact any point of $Q$ and a different point outside
$D$ would give a surviving pair, and when $D\subsetneq Q$ one can use a
point of $D$ and one of $Q\setminus D$.

Otherwise $R$ contains $A\setminus E$. It cannot contain all of $E$,
since $PQ$ needs a vertex. Hence it contains $D\setminus Q$ and either
all of $Q$ or all of $P$. The remaining budget $|E|$ satisfies
\[
 |E|\ge |D\setminus Q|+\min(|Q|,|P|)=|D\cup Q|\ge |D|\ge |E|.
\]
This gives the second row if $Q$ is taken. Taking $P$ instead requires
$|P|=|Q|$ and leaves $Q$ and $C\setminus D$ uncovered in $C$.
Their cross pairs force $D=C$. This gives the last row, and direct
substitution verifies all three.
\end{proof}

Thus all two-vertex maximisers come from the covers above for $j=2m$
or from one application of Proposition~\ref{rule} for $j=2m+1$.
In the latter case the deficits are $0$ and $1$.

\section{Three vertices}\label{three}
Put $\epsilon=\ind_{\{xyz\in H\}}$. Counting by the number of new vertices
in each edge, the remaining assertion of Theorem~\ref{main} is
\begin{equation}\label{target}
 s_{xy}+s_{xz}+s_{yz}+\epsilon\le d_x+d_y+d_z+1 .
\end{equation}
If $\epsilon=1$, condition~\eqref{common} gives $\sum |S_{uv}|\le6m$,
so $\sum s_{uv}\le0$. Equality requires all three deficits to vanish.
Then~\eqref{cost} makes every excess nonpositive, hence each is zero.
Conversely, when $\epsilon=1$, three links of size $M$ and three
sets $S_{uv}$ of size $2m$ give equality.

For $\epsilon=0$ put $\ell_{uv}=d_u+d_v-2s_{uv}+1$. This is nonnegative
for $s_{uv}<0$ and also for $s_{uv}=k\ge0$, since
\[
 \bin{k+1}-(2k-1)=\frac{(k-1)(k-2)}2\ge0
 \qquad(k\in\zz).
\]
Summing yields $2\sum s_{uv}\le2\sum d_u+3$.
The left side is even, proving~\eqref{target}. Adding one vertex to each
part gives three links of size $M$, three sets of size $2m$, and the
new triple. This finishes the proof of Theorem~\ref{main}.

\subsection{When the new triple is present}
\begin{theorem}\label{present}
Up to naming the three new vertices $x_i$, the following list gives all
equality cases with $\epsilon=1$. Choose $1\le q\le m$ and $D_i\subseteq V_i$
of size $q$ for each $i$. Use
\begin{align}
 L_{x_i}&=F_i(D_{i+1},D_{i+2}),\notag\\
 V\setminus S_{x_i x_{i+1}}&=(V_i\setminus D_i)\cup D_{i+2}.\label{twisted}
\end{align}
For $q=m$ there is also the choice $V\setminus S_{x_i x_{i+1}}=V_{i+1}$
for every $i$, giving the ordinary cyclic extension.
The number for fixed old labels, ignoring permutations of the new ones, is
$1+\sum_{q=1}^m\binom mq^3$.
\end{theorem}

\begin{proof}
The three covers have size $m$ each and partition $V$ by~\eqref{common}.
For $m=1$ two equal paths would force their middle vertex into one cover
and leave no way to cover both other intersections disjointly. The three
distinct paths give two cyclic choices of endpoints, as stated.

For $m\ge2$, Lemma~\ref{cover} forces three distinct centres. Write
$L_{x_i}=F_i(Y_i,Z_i)$, $p_i=|Y_i|$, $q_i=|Z_i|$, all normalised.
Call $L_{x_i}$ ordinary when $q_i=m$.
Suppose first that some cover is the entire following class, say
$V\setminus S_{x_0 x_1}=B$. The first row forces $x_0$ ordinary and
$Y_1=C$. The cover for $x_2 x_0$ must avoid $B$. Its three options in
the table are $A$, $B$, and $Y_2\cup(B\setminus Z_2)$ when allowed.
Avoiding $B$ forces $Z_2=B$ and the cover $A$ in every case. The remaining
cover is $C$, so $x_1$ too is ordinary.

Otherwise the last two rows applied to every successive pair give
$Z_i\subseteq Y_{i+1}$ and $p_{i+1}=q_{i+1}$. Going round the cycle gives
$q_i=q$ for every $i$, and $Z_i=Y_{i+1}$. If $q<m$ only the second row
applies. If $q=m$ the last row would give the excluded following class.
Thus we get~\eqref{twisted} with $D_i=Y_{i-1}$.
Conversely its three sets of omitted vertices partition $V$ and satisfy
the cover condition. Uniqueness of normalised links gives the count.
\end{proof}

\newpage
\subsection{When the new triple is absent}\label{absent}
Equality now means $\sum\ell_{uv}=1$. Two pairs have slack zero and
the other has slack one. Name the common endpoint of the zero-slack
pairs $x$. Each such pair is tight with excess $1$ or $2$.
The following is therefore an exact recursive prescription.
Generate two pairs $xy,xz$ by Proposition~\ref{rule} with these excesses,
retaining those with the same $L_x$. If $d_y+d_z$ is even, choose any
independent set of $L_y\cap L_z$ of size $2m+(d_y+d_z)/2$ for $S_{yz}$,
discarding the choice of pairs if no such set exists. These instructions
are sufficient by~\eqref{adm}--\eqref{common} and the slack sum.

For clarity, the possible numbers before testing the graphs are shown below,
up to permutation, with the names in each row chosen for ease of comparison.
For the zero-slack naming take $a=s_{xy},b=s_{xz}\in\{1,2\}$ and
$0\le d_x\le\min(2a-1,2b-1)$. Substitute
$d_y=2a-1-d_x$, $d_z=2b-1-d_x$ and $s_{yz}=(d_y+d_z)/2$.
Keeping integers with $\bin{s_{yz}+1}\le d_y+d_z$ gives the eight rows.
\[
\begin{array}{cc@{\qquad\qquad}cc}
\toprule
(s_{xy},s_{xz},s_{yz})&(d_x,d_y,d_z)&(s_{xy},s_{xz},s_{yz})&(d_x,d_y,d_z)\\
\midrule
(1,1,0)&(1,0,0)&(1,1,2)&(0,2,1)\\
(2,2,0)&(3,0,0)&(1,2,2)&(1,1,2)\\
(2,2,3)&(0,3,3)&(1,2,2)&(1,0,3)\\
(1,1,1)&(1,1,0)&(2,2,2)&(2,2,1)\\
\bottomrule
\end{array}
\]
These are necessary numerical conditions. We do not know whether any
row other than the first on the left is realised for some $m$.

\head{A shared deficit.}
Write $(A,B,C)=(V_0,V_1,V_2)$.
Choose $b\in B$, put $U=B\setminus\{b\}$ and use
\begin{align*}
 L_x&=AB\cup UC\cup\{b\}U\cup[C],\\
 L_y&=AC\cup AU\cup\{b\}C\cup[B],\\
 L_z&=AC\cup BC\cup[A],\\
 S_{xy}&=S_{xz}=A\cup\{b\}\cup C,\qquad S_{yz}=A\cup B .
\end{align*}
Here $L_y=F_2(A,U)$ and $L_z=F_1(C,A)$. The first link has no
$AC$ pairs, $A$ is independent, and each vertex of $C$ sees just $U$
in $B$, an independent set. The intersections in order $xy,xz,yz$ are
$AU\cup\{b\}U$, $UC$ and $AC\cup\{b\}C$. Thus~\eqref{ind} holds.
The first link has $m^2+m(m-1)+m-1+\bin m=M-1$ edges.
The other two are maximum. This realises the first row even for $m=1$,
when $L_y=L_z$.

\section{Deleting edges of the core}\label{perturb}
We now work on $V$ alone, allowing arbitrary changes to $T$. The
link estimate still controls the cost of vertices incident with many
deletions. Write $\mathcal M=T\setminus H$, $\mathcal B=H\setminus T$
and $b=|\mathcal M|$.

\begin{theorem}\label{pert}
For every tetrahedron-free $H$ on $V$,
\[
 |\mathcal B|\le b+800\,b^{4/3}/m .
\]
In particular $\max(0,e(H)-e(T))=o(b)$ when $0<b=o(m^3)$.
\end{theorem}

This does not exclude a positive gain. The linear term in the bound for
$|\mathcal B|$ cannot be decreased, as Appendix~\ref{orient} shows.

\begin{lemma}\label{sampling}
If an ordinary graph on $V$ has $D$ triangles supported on edges of $T$,
then its number of edges is at most $5m^2/2+(7/2)\sqrt{Dm}$.
\end{lemma}
\begin{proof}
Theorem~\ref{link} covers $D=0$, and $D\ge m^3$ is trivial. Otherwise
draw $q=\lceil\sqrt{m^3/D}\rceil$ independent uniform samples with replacement
from each part. Join positions whose sampled vertices are adjacent.
If the original count is $e$, the expected count is at least
$q^2e/m^2-3q/2$. Indeed cross edges scale by $q^2/m^2$ and internal
edges by $q(q-1)/m^2$. The expected number of forbidden triangles is
at most $Dq^3/m^3$, by counting placements of each triangle on positions.
Repeated vertices cannot form a triangle. Delete at most one edge per
such triangle and apply Theorem~\ref{link} at order $q$. Dropping its
negative linear term gives
\[
 e/m^2\le5/2+3/(2q)+Dq/m^3
 \le 5/2+(7/2)\sqrt{D/m^3}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pert}]
For $U\subseteq V$ set $\omega=3m-|U|$ and use subscripts $U$ for
restrictions to $U$. Each missing edge in $\mathcal M_U$ contributes to a
count $d(p)$ at all three pairs $p$ if transversal, and only at its
within-class pair otherwise.
For an added triple $f\in\mathcal B_U$ we have
\begin{equation}\label{force}
 \sum_{p\in[f]}d(p)\ge m-\omega .
\end{equation}
For $xyy'$ with $x\in V_i$, $y,y'\in V_{i+1}$, each $z\in U\cap V_{i+2}$
forces one of $xyz,xy'z,yy'z$ to be missing. For an added triple within
a class use $z$ in the next class. This proves~\eqref{force}.
With $U=V$ each cross pair occurs in at most $m$ added triples and each
within-class pair in at most $2m$. Summing gives $|\mathcal B|\le3b$,
which suffices for $b=0$ or $t=b^{1/3}/m>1/4$.

\head{Pairs on the remaining vertices.}
Assume $0<t\le1/4$. Remove to $W$ the vertices incident with more than
$tm^2$ missing edges and put $U=V\setminus W$. Thus
$\omega=|W|\le3t^2m\le m/4$. Call a pair in $U$ heavy if $d(p)\ge m/4$,
and write $P$ for the graph of heavy pairs. We have
$|P|\le12b/m$ and $\max_v\deg_P(v)\le8tm$,
since at most two contributions per incident missing edge involve a
specified vertex. Let $D$ count the unused edges in $\mathcal M_U$,
those contributing to no heavy pair. Then
\begin{equation}\label{unused}
 \sum_{p\in P}d(p)\le|\mathcal M_U|-D+8tm|P|.
\end{equation}
Indeed $h\ge1$ contributions cost at most $1+\bin h$, and pairs of
incident heavy pairs number at most $\sum_v\bin{\deg_P(v)}\le8tm|P|$.

Assign each $f\in\mathcal B_U$ to a pair maximising $d$ on $f$.
By~\eqref{force} this pair is heavy. Separate assignments to within-class
pairs whose third point is in the preceding class, calling these reverse.
In all other assignments to a fixed pair $p$ the third points lie in
a single class. For a cross pair it is the later of the two classes,
and for an internal pair it is its own class.
If there are $s$ such assignments, then
\[
 s(m-\omega-d(p))\le 2tm^2,\qquad s\le d(p)+\omega+8tm .
\]
For the first inequality sum~\eqref{force} over those assignments.
At either endpoint of $p$, each incident missing edge contributes to
at most one other pair in the sum. For a transversal the third points
being summed over lie in a fixed class, and a nontransversal contributes
only at its repeated class. For the second inequality use $s\le m$ and,
if $s>d(p)$, divide by $s\ge m/4$.

\newpage
\head{Reverse assignments.}
Fix a heavy pair $yy'$ and let $X$ be the $r$ third points in the
preceding class assigned to it. Each $xx'\in[X]$ forces $xx'y$ or
$xx'y'$ to be missing. If $xx'$ is not heavy this missing edge is
unused, as it contributes only at $xx'$. At most $4tmr$ pairs of $X$
are heavy. For $r>40tm+1$ this produces at least
$\bin r-4tmr\ge16tmr$ distinct unused edges. Each can be used for at
most $8tm$ choices of $yy'$, since its singleton in the later class
is specified and has at most $8tm$ heavy neighbours. Thus the sum of
these large $r$ is at most $D/2$. The others sum to at most
$(40tm+1)|P|$. Using~\eqref{unused}, $\omega\le tm$ and $tm\ge1$ gives
\begin{equation}\label{net}
 |\mathcal B_U|-|\mathcal M_U|\le58tm|P|-D/2\le696tb-D/2 .
\end{equation}

\head{Restoring $W$.}
In the link of $w\in W$ on $U$, delete the pairs of $P$ and restore
the part sizes by isolated vertices. Every remaining forbidden triangle
is an unused missing edge. Indeed its triple must be missing to avoid a
tetrahedron through $w$, and it contains no heavy pair.
Lemma~\ref{sampling} bounds the original link by
$5m^2/2+(7/2)\sqrt{Dm}+|P|$. At most $3\omega^2m/2$ triples meet $W$
twice or more. Each vertex of $T$ has degree $(5m^2-3m)/2$ and each
pair codegree at most $2m$. Thus at least $\omega(5m^2-3m)/2-\omega^2m$
old edges meet $W$, by subtracting pair overlaps. Together with~\eqref{net},
\[
 |\mathcal B|-b\le696tb-D/2+
 \omega\big((7/2)\sqrt{Dm}+|P|+3m/2\big)+5\omega^2m/2 .
\]
Use $(7/2)\omega\sqrt{Dm}\le D/2+(49/8)\omega^2m$,
$\omega m\le\omega^2m\le9tb$ and $\omega|P|\le36t^2b\le9tb$.
The resulting coefficient of $tb$ is at most $696+9(49/8+4)+9<800$.
\end{proof}

\appendix
\section{Balanced orientations}\label{orient}
We give a finite comparison with the orientation construction. Let
$\Gamma$ orient the complete tripartite graph on $V$, with no directed
four-cycle between two parts. Let $F(\Gamma)$ retain the triples with no
isolated vertex and no vertex of outdegree two within the triple.
Between consecutive classes the forward neighbourhoods are nested by
inclusion, since two incomparable ones give just such a four-cycle.

\begin{proposition}\label{orientprop}
$F(\Gamma)$ is tetrahedron-free and
\[
 e(T)-e(F(\Gamma))=\tfrac12\sum_v(d^+(v)-m)^2 .
\]
Write $\delta=\sum_v|d^+(v)-m|$. The minimum number $a$ of arc reversals
needed to reach an orientation of this kind with all outdegrees $m$
satisfies $\delta/2\le a\le7\delta/2$. Up to permutations within the
three fixed parts, there are $2^m$ such regular orientations.
\end{proposition}

\begin{proof}
In a tetrahedron of $F(\Gamma)$ the nonadjacent pairs form a matching, so there are
at least four arcs. Each vertex sends at most one, leaving exactly a
directed four-cycle on two classes. This was excluded. A missing triple
is either within one class or has a unique vertex sending two arcs.
Hence the missing count is $3\binom m3+\sum_v\bin{d^+(v)}$.
Since $\sum_v d^+(v)=3m^2$, comparison with the cyclic orientation
gives the identity. A single reversal changes $\delta$ by at most two.

For $v\in V_i$, let $\alpha(v)$ count arcs sent to $V_{i+1}$ and
$\beta(v)$ arcs received from $V_{i-1}$. Thus $\alpha-\beta=d^+-m$.
Write $\delta_i=\sum_{v\in V_i}|\alpha(v)-\beta(v)|$. Sort the values
of $\alpha$ in $V_i$ decreasingly to form the row lengths of a diagram
$f_i$ in the $m$ by $m$ square. By nesting, the sorted values of $\beta$
on $V_{i+1}$ give its transpose $f_i^*$. Use the symmetric difference
distance $\|f-g\|$, equivalently the sum of absolute row differences.
Matching sorted lengths minimises that sum by uncrossing inverted pairs, so
$\|f_{i+1}-f_i^*\|\le\delta_{i+1}$.

Transposition preserves distance. Going round the three classes gives
$\|f_j-f_j^*\|\le\delta$. Set $h=f_j\cap f_j^*$, a symmetric diagram
at distance at most $\delta/2$ from $f_j$. The distances of $f_{j+1}$
and $f_{j+2}$ from $h$ are at most $\delta/2+\delta_{j+1}$ and
$\delta/2+\delta_{j+1}+\delta_{j+2}$. Averaging over $j$ gives some $h$
with $\sum_i\|f_i-h\|\le5\delta/2$.

Rank each class by decreasing $\alpha$, breaking ties arbitrarily.
Send a forward arc precisely when the two ranks form a cell of $h$.
Symmetry gives outdegree $m$ everywhere. For each $v$, its old and new
incoming neighbourhoods from the preceding class are initial segments
in the same ranking, of lengths $\beta(v)$ and the row length of $h$
at its rank. Comparing both lengths to $\alpha(v)$ bounds the number
of reversals by $\delta+5\delta/2$.

For $\delta=0$ the orientation already has this form and its sorted rows
recover $h$. A symmetric diagram in a square of positive side has either
a full first row or an empty last row, exclusively. Deleting that row
and the matching column gives a smaller symmetric diagram, and either
operation can be reversed uniquely. Thus there are $2^m$ choices.
\end{proof}

This recursion also gives a threshold description of the Kostochka
type. Take real weights $w_s$ on the ranks, with $(s,t)$ a cell exactly
when $w_s+w_t<0$. Assign weights inductively to the smaller diagram,
then give the removed rank a nonzero weight of larger absolute value,
negative for a full row and positive for an empty one.

For example, the links in~\eqref{twisted} arise by placing $x_i$ in
$V_i$, sending its arcs to $D_{i+1}\cup(V_{i+2}\setminus D_{i+2})$
among old vertices, and orienting $x_{i+1}\to x_i$. The old vertices completing $x_i x_{i+1}$ are precisely those in
$D_i\cup V_{i+1}\cup(V_{i+2}\setminus D_{i+2})$, by inspection of the three
possible classes. The forward row
lengths in each enlarged part are $m+1$ on $D_i$, $m$ on its old
complement and $q$ at $x_i$. These rows form a symmetric diagram.
The count in Proposition~\ref{orientprop} concerns orientations,
with the parts fixed.

To see sharpness of the linear term in Theorem~\ref{pert}, reverse
the three arcs among one chosen vertex per class in the cyclic orientation.
The rows stay nested and every outdegree stays $m$. For $m\ge2$ a
transversal with exactly two chosen points loses its cyclic orientation
and hence its edge. Only triples containing a reversed pair can change,
so $0<b\le3(3m-2)$ and $|\mathcal B|=b$.

\section{A four-set identity}\label{variance}
For any tetrahedron-free $3$-graph on $n\ge4$ vertices let $p$ be its
edge density, $q_j$ the proportion of four-sets with $j$ edges, and
$\sigma^2$ the population variance of the unnormalised pair codegrees.
Then
\[
 q_1+q_2+\frac{6\sigma^2}{(n-2)(n-3)}
 =4p+\frac{6p}{n-3}-\frac{6p^2(n-2)}{n-3}.
\]
Indeed $4p=q_1+2q_2+3q_3$. Each pair of edges sharing a pair determines
one four-set, so $(q_2+3q_3)\binom n4=\sum_{uv}\bin{d(uv)}$, summing over
unordered pairs. Substitute mean codegree $p(n-2)$ and subtract.
At a fixed extremal extension count this relates the variation in
codegrees to the two induced statistics without assuming $q_1=0$.

\newpage
\section{Provenance and checks}\label{record}
Mack Grenfell contributed the research direction and supplied the
working material. Earlier Claude Opus 5.6 reports developed the grouping
argument, the equality analysis, the two-vertex deletion method, the
three-vertex rounding argument and the orientation and variance calculations.
The supplied working notes sharpened the integer link bound and developed
the perturbation estimate. OpenAI Codex prepared this text, reworked the
proofs, derived the cover and recursive equality descriptions and
Theorem~\ref{present}, and wrote the accompanying checks. This is
AI-assisted work without a claim of human verification or peer review.

The Lean file checks integer inequalities and their equality implications,
conditional on the graph estimates. For $m\le2$ the Python tests enumerate all admissible
links and optimise over their intersections. At $m=3$ they branch on
forbidden triangles to enumerate maximum links. To find equality with
$xyz$ absent at this order they use the two tight pairs as a search
reduction. The table fixes the old labels and ignores permutations of
the new vertices.
\[
\begin{array}{@{}lrrr@{}}
\toprule
 m&1&2&3\\
\midrule
 \text{Maximum links}&3&25&93\\
 \text{Three new vertices, }xyz\in H&2&10&56\\
 \text{Three new vertices, }xyz\notin H&3&6&9\\
\bottomrule
\end{array}
\]
At these orders every equality case without $xyz$ is given by the shared
deficit example in Section~\ref{absent}, up to rotation and new labels. No proof in the paper depends on these enumerations.

The comparisons in Section~\ref{setup} are limited to the formulations
and constructions indicated. The references below give context for the construction and related extremal questions. No theorem in the proofs is imported from them, and
no claim of priority or of a complete literature survey is made.

\end{document}